\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathptmx,courier}
\usepackage[letterpaper,textwidth=5.65in,textheight=8.25in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{microtype}
\usepackage{titlesec,fancyhdr}
\usepackage[authoryear,square]{natbib}
\usepackage[hidelinks,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Counterexamples to Walther's ideal equality},pdfauthor={Qiyue Tang}}
\titleformat{\section}{\centering\normalfont\bfseries}{\thesection.}{0.5em}{}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{0.5em}{}[.]
\titlespacing*{\section}{0pt}{2.3ex plus 1ex minus .2ex}{1.5ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus .7ex minus .2ex}{.6em}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\af}{\mathfrak a}
\newcommand{\fall}[2]{#1_{\underline{#2}}}
\allowdisplaybreaks[1]

\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Counterexamples to Walther's ideal equality}\par
\vspace{12pt}
{\large\scshape Qiyue Tang}\par
\vspace{5pt}
November 24, 2026
\end{center}
\vspace{7pt}
\begin{quotation}\noindent
We disprove the equality
$\af_{f,s+1}=(f,f_x,f_y)$ in Walther's Question~1.4 by an
infinite family of irreducible plane curves.
\end{quotation}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\section{Introduction}

Let $d\geq1$ be an integer and $R=\C[x_1,\ldots,x_d]$.
Write $D=R\langle\partial_1,\ldots,\partial_d\rangle$ for its Weyl
algebra, and fix a nonconstant $f\in R$.
Here $\partial_i=\partial/\partial x_i$, $f_{x_i}=\partial_i f$,
and $s$ commutes with $D$.
The symbol $f^s$ generates a free rank-one $R[f^{-1},s]$-module with action
\begin{equation}\label{eq:formal-action}
 \partial_i(hf^s)=
 \left(\partial_i h+s h\frac{f_{x_i}}f\right)f^s,
 \qquad h\in R[f^{-1},s].
\end{equation}
We write $f^{s+j}=f^jf^s$ for $j\in\mathbb Z$.
Functional equations over $D[s]$ are interpreted in this module.

These equations arose in the study of the analytic continuation of
complex powers of a polynomial.
\citet[Theorem~$1'$]{Bernstein1972} proved that there exist
$P(s)\in D[s]$ and a nonzero $b(s)\in\C[s]$ satisfying
\[
 P(s)f^{s+1}=b(s)f^s.
\]
The scalar polynomials that occur in such equations form a nonzero ideal
of $\C[s]$. Its monic generator is the Bernstein--Sato polynomial $b_f(s)$.
\citet{Kashiwara1976} gave a holonomic proof in the analytic setting and
proved that the roots are strictly negative rational numbers
\citep[Corollary~5.2]{Kashiwara1976}.

For a fixed scalar factor $q(s)\in\C[s]$, one can instead vary the
spatial multiplier. This gives the coefficient ideal
\begin{equation}\label{eq:ideal-definition}
 \af_{f,q(s)}
 =\{g\in R:q(s)g f^s\in D[s]f^{s+1}\}.
\end{equation}
It is an ideal because $D[s]f^{s+1}$ is an $R$-submodule.
The definition of $b_f$ gives
\[
 1\in\af_{f,q(s)}\quad\Longleftrightarrow\quad b_f(s)\mid q(s).
\]
\citet[Definition~2.1]{Walther2005} introduced these ideals in his study
of homogeneous polynomials and generic hyperplane arrangements.
For homogeneous $f$, his Lemma~2.2 obtains a divisibility bound for
$b_f(s)$ from the containment of a power of the homogeneous maximal ideal
in $\af_{f,q(s)}$. The argument applies the Euler relation successively
to the spatial multipliers.

Put
\[
 I_f=(f,f_{x_1},\ldots,f_{x_d}),
\]
the Tjurina ideal, denoted by $\operatorname{Jac}(f)$ in
\citet{Walther2015}.
The identities
\[
 \partial_i f^{s+1}=(s+1)f_{x_i}f^s,
 \qquad (s+1)f^{s+1}=(s+1)f f^s
\]
show that $I_f\subseteq\af_{f,s+1}$.
In his survey, \citet[Question~1.4, p.~393]{Walther2015} asks whether
\begin{equation}\label{eq:Walther-question}
 \af_{f,s+1}=I_f
\end{equation}
holds for every nonconstant polynomial. The motivation given there is
the relation between $b_f(s)$ and the cohomology of the Milnor fibre.
We give the following infinite family of counterexamples.

\begin{theorem}\label{thm:main}
For every integer $m\geq3$, set
\[
 f_m=x^{2m+1}+y^{2m-1}+x^my^m,
 \qquad g_m=x^{m-1}y^{m+1}.
\]
The polynomial $f_m$ is irreducible in $\C[x,y]$, and
\[
 g_m\in\af_{f_m,s+1}\setminus(f_m,\partial_xf_m,\partial_yf_m).
\]
In particular, $I_{f_m}\subsetneq\af_{f_m,s+1}$.
\end{theorem}

Earlier functional equations already yield strict inclusion.
In his study of total-symbol assertions,
\citet[Example~2.28, pp.~144--145]{Yano1978} constructed a polynomial
differential operator for $x^6+t x^5y-y^5$, with $t\ne0$, whose spatial
multiplier has nonzero class modulo the Tjurina ideal.
His example therefore implies a negative answer to the later
question~\eqref{eq:Walther-question}.

The member $f_3$ occurs in the deformation family of $x^7+y^5$
studied by \citet{Kato1981}.
Kato stratified a family with constant Milnor number according to its
Bernstein--Sato polynomial. For
\[
 F_t=\frac{\xi^7}{7}+\frac{\eta^5}{5}-t\xi^3\eta^3,\qquad t\ne0,
\]
his equation~(2.1.5), on p.~8, gives a second-order operator $P_2(s)$
with holomorphic coefficients near the origin such that
\[
 P_2(s)F_t^s=-\frac{72t^4}{35^2}\xi^5\eta^2\,sF_t^{s-1}.
\]
Under
\[
 \xi=7^{1/7}x,\qquad \eta=5^{1/5}y,\qquad
 t=-7^{-3/7}5^{-3/5},
\]
we have $F_t=f_3$, and the multiplier becomes $c x^5y^2$, where
\[
 c=-\frac{72}{35^2}
       \left(7^{-3/7}5^{-3/5}\right)^4 7^{5/7}5^{2/5}
   =-\frac{72}{7^3 5^4}\ne0.
\]
Let $\widetilde P_2(s)$ be obtained by the above substitutions and
$\partial_\xi=7^{-1/7}\partial_x$,
$\partial_\eta=5^{-1/5}\partial_y$. Then
\[
 \widetilde P_2(s+1)f_3^{s+1}
 =c(s+1)x^5y^2 f_3^s.
\]
Since $x^2(f_3)_y=3x^5y^2+5g_3$, it follows that
\[
 \frac15\left(x^2\partial_y-\frac3c\widetilde P_2(s+1)\right)
 f_3^{s+1}=(s+1)g_3 f_3^s.
\]
Thus Kato's equation already gives the local analytic membership
for $g_3$.

For deformations of $x^p+y^q$ with constant Milnor number, where
$p,q\geq2$ are coprime integers, \citet{CassouNogues1987} described
the variation of the Bernstein--Sato roots by a matrix of residue
polynomials.
\citet{BGMM1989} developed an algorithm for the Bernstein--Sato
polynomial and a corresponding functional equation for
Newton-nondegenerate singularities, with a detailed treatment of
semiquasihomogeneous deformations.
Kato's family also appears in the study of Jacobian relation ideals
and Kashiwara operators by
\citet[Section~6.1]{AlvarezPlanas2021}.

For reduced hypersurfaces,
\citet[Theorem~1.15]{LorinczYang2026} bound $\af_{f,s+1}$ by the
intersection of the adjoint ideal and $\sqrt{I_f}$.
Their Example~6.12 gives
\[
 I_{x^2+y^3}=\af_{x^2+y^3,s+1}=(x,y^2),
\]
whereas that upper bound is $(x,y)$.

The proof below constructs a polynomial differential operator for
every member of Theorem~\ref{thm:main}.
The Euler operators and shifted products follow the construction for
functions of simplex type in
\citet[Section~5, pp.~128--133]{Yano1978}.
Two monomial relations give scalar factors whose roots in $u=s+1$
have opposite signs. An explicit polynomial B\'ezout identity
removes the factors.
Sections~\ref{sec:euler} and~\ref{sec:equation} give this construction.
Section~\ref{sec:ideal} proves nonmembership in the Tjurina ideal and
irreducibility.

\section{Euler operators}\label{sec:euler}

Fix an integer $m\geq3$ for the rest of the proof, and write $f=f_m$ and
$g=g_m$. Set
\[
 u=s+1,\qquad X=x\partial_x,\qquad Y=y\partial_y.
\]
We work in the free module
\[
 N=\Q[x,y,f^{-1},u]F,\qquad F=f^u,
\]
with the action~\eqref{eq:formal-action}, using $u$ in place of $s$.
For an integer $j$, the expression $f^{u-j}$ means $f^{-j}F$.
The coefficient ring is a domain, so multiplication by $x$ on $N$ is
injective. Products of operators act from right to left, and
$[P,Q]=PQ-QP$.

\subsection{Three commuting operators}

Define
\begin{equation}\label{eq:ABC}
 \begin{aligned}
 A&=-(m-1)X-mY+m(2m-1)u,\\
 B&=-mX-(m+1)Y+m(2m+1)u,\\
 C&=(2m-1)X+(2m+1)Y-(4m^2-1)u.
 \end{aligned}
\end{equation}
The operators $X,Y,u$ commute, so $A,B,C$ commute.
Collecting the coefficients of $X,Y,u$ gives
\begin{equation}\label{eq:linear-relations}
 A+B+C=u,\qquad
 X=(2m+1)A+mC,\qquad
 Y=(2m-1)B+mC.
\end{equation}
Write
\[
 z_1=x^{2m+1},\qquad z_2=y^{2m-1},\qquad z_3=x^my^m,
 \qquad f=z_1+z_2+z_3.
\]
The derivatives
\[
 f_x=(2m+1)x^{2m}+m x^{m-1}y^m,\qquad
 f_y=(2m-1)y^{2m-2}+m x^my^{m-1}
\]
give the polynomial identities
\begin{equation}\label{eq:euler-polynomials}
 \begin{aligned}
 -(m-1)xf_x-myf_y+m(2m-1)f&=z_1,\\
 -mxf_x-(m+1)yf_y+m(2m+1)f&=z_2,\\
 (2m-1)xf_x+(2m+1)yf_y-(4m^2-1)f&=z_3.
 \end{aligned}
\end{equation}
Applying~\eqref{eq:formal-action} therefore gives
\begin{equation}\label{eq:selector-action}
 AF=uz_1f^{u-1},\qquad BF=uz_2f^{u-1},\qquad CF=uz_3f^{u-1}.
\end{equation}

\subsection{Shifted products}

For an operator $L$ and an integer $r\geq0$, put
\[
 \fall{(L)}{r}=L(L-1)\cdots(L-r+1),\qquad
 \fall{(L)}0=1.
\]
All empty products below are $1$.
We claim that, for nonnegative integers $i,j,k$ and $\ell=i+j+k$,
\begin{equation}\label{eq:falling-action}
 \fall{(A)}i\fall{(B)}j\fall{(C)}k F
 =\fall{(u)}{\ell} z_1^i z_2^j z_3^k f^{u-\ell}.
\end{equation}

To prove it, let $h=z_1^iz_2^jz_3^k$. Its exponents give
\[
 Xh=((2m+1)i+mk)h,\qquad
 Yh=((2m-1)j+mk)h.
\]
Consequently
\begin{equation}\label{eq:monomial-commutators}
 \begin{aligned}
 \relax[A,h]&=(i-m(2m-1)\ell)h,\\
 [B,h]&=(j-m(2m+1)\ell)h,\\
 [C,h]&=(k+(4m^2-1)\ell)h.
 \end{aligned}
\end{equation}
For example, the coefficient in the first line is
\[
 -(m-1)((2m+1)i+mk)-m((2m-1)j+mk)
 =i-m(2m-1)(i+j+k).
\]
The product rule and~\eqref{eq:euler-polynomials} now give
\begin{align*}
 (A-i)(hf^{u-\ell})
 &=m(2m-1)(u-\ell)hf^{u-\ell}\\
 &\quad +(u-\ell)h(z_1-m(2m-1)f)f^{u-\ell-1}\\
 &=(u-\ell)z_1h f^{u-\ell-1},\\
 (B-j)(hf^{u-\ell})
 &=m(2m+1)(u-\ell)hf^{u-\ell}\\
 &\quad +(u-\ell)h(z_2-m(2m+1)f)f^{u-\ell-1}\\
 &=(u-\ell)z_2h f^{u-\ell-1},\\
 (C-k)(hf^{u-\ell})
 &=-(4m^2-1)(u-\ell)hf^{u-\ell}\\
 &\quad +(u-\ell)h(z_3+(4m^2-1)f)f^{u-\ell-1}\\
 &=(u-\ell)z_3h f^{u-\ell-1}.
\end{align*}
The case $i=j=k=0$ of~\eqref{eq:falling-action} is immediate.
Each of the three displayed calculations increments the corresponding
index by one. Since $A,B,C$ commute and $u$ is central, induction on
$\ell$ proves~\eqref{eq:falling-action}.

The two monomial relations needed below are
\begin{equation}\label{eq:monomial-relations}
 xz_3^2=yz_1z_2,\qquad z_3^{2m-1}=xz_1^{m-1}z_2^m.
\end{equation}
In the first relation both sides are $x^{2m+1}y^{2m}$.
In the second, the $x$-exponents agree because
$1+(2m+1)(m-1)=m(2m-1)$, and the $y$-exponents are both $m(2m-1)$.
The total shifted-product lengths are equal on the two sides of each
relation. Thus~\eqref{eq:falling-action} yields
\begin{equation}\label{eq:annihilators}
 \begin{aligned}
 \relax[xC(C-1)-yAB]F&=0,\\
 [\fall{(C)}{2m-1}
       -x\fall{(A)}{m-1}\fall{(B)}m]F&=0.
 \end{aligned}
\end{equation}

\section{The functional equation}\label{sec:equation}

Set
\[
 w=ugf^{u-1}\in N.
\]
We construct an operator $P$ with coefficients in $\Q[x,y,u]$ such that
$PF=w$.

\subsection{Two equations for the target}

Equation~\eqref{eq:selector-action} gives
\begin{equation}\label{eq:target-monomials}
 xw=yCF,\qquad y^{m-2}w=x^{m-1}BF.
\end{equation}
Indeed, the respective spatial multipliers on both sides are
$x^my^{m+1}$ and $x^{m-1}y^{2m-1}$.

From~\eqref{eq:ABC},
\[
 [B,x]=-mx,\qquad [B,y]=-(m+1)y.
\]
Hence
\[
 x(B+1)w=(B+m+1)xw=(B+m+1)yCF=yBCF.
\]
Using $mC=X-(2m+1)A$, $BX=XB$, and the first
identity in~\eqref{eq:annihilators}, we obtain
\begin{align*}
 mx(B+1)w
 &=yB\bigl(X-(2m+1)A\bigr)F\\
 &=xy\partial_xBF-(2m+1)yABF\\
 &=x\bigl[y\partial_xB-(2m+1)C(C-1)\bigr]F.
\end{align*}
Multiplication by $x$ is injective on $N$, so
\begin{equation}\label{eq:B-target}
 m(B+1)w=
 \bigl[y\partial_xB-(2m+1)C(C-1)\bigr]F.
\end{equation}
Applying $\partial_x$ to $xw=yCF$ also gives
\begin{equation}\label{eq:X-target}
 (X+1)w=y\partial_xCF.
\end{equation}

Define the central polynomial and the two operators
\begin{equation}\label{eq:lambda-HG}
 \begin{aligned}
 \lambda&=\frac{2m+1}{m+1}u,\\
 H&=\frac{(2m+1)C(C-1)-y\partial_xB-m^2y\partial_xC}
          {m(m+1)},\\
 G&=(2m-1)y\partial_xC+(2m+1)H.
 \end{aligned}
\end{equation}
The denominators in this display are nonzero integers.
The definitions give
\begin{align*}
 B+1&=-m(X+1)-(m+1)(Y-1-m\lambda),\\
 C-2-\lambda&=(2m-1)(X+1)+(2m+1)(Y-1-m\lambda).
\end{align*}
Multiply the first identity by $m$, apply it to $w$, and
use~\eqref{eq:B-target} and~\eqref{eq:X-target}.
Division by $-m(m+1)$ gives the first equation below;
the second follows from the second identity:
\begin{equation}\label{eq:target-linear}
 (Y-1-m\lambda)w=HF,\qquad
 (C-2-\lambda)w=GF.
\end{equation}

\subsection{Scalar factors}

Put
\[
 E(z)=\prod_{k=1}^{m-2}(z+k),\qquad
 T(z)=\prod_{j=1}^{2m-2}(z-j).
\]
For an integer $r\geq1$ and $a_1,\ldots,a_r\in\Q$, put
$\Phi(z)=\prod_{i=1}^r(z-a_i)$ and use the polynomial divided difference
\begin{equation}\label{eq:divided-difference}
 \begin{aligned}
 \Delta_\Phi(z,t)
 &=\frac{\Phi(z)-\Phi(t)}{z-t}\\
 &=\sum_{j=1}^r
   \left(\prod_{1\leq i<j}(z-a_i)\right)
   \left(\prod_{j<i\leq r}(t-a_i)\right).
 \end{aligned}
\end{equation}
Here $z,t$ are commuting indeterminates. Multiplication of the last
line by $z-t$ telescopes to $\Phi(z)-\Phi(t)$.
Thus the displayed sum defines $\Delta_\Phi\in\Q[z,t]$.
We apply this identity to $E,T$ with a central second argument.

The Weyl relation gives
\begin{equation}\label{eq:weyl-factorial}
 \partial_y^r y^r=\prod_{k=1}^r(Y+k)\qquad(r\geq0).
\end{equation}
The product rule gives $(Y+1)y^r=y^r(Y+r+1)$. Therefore
\[
 \partial_y^{r+1}y^{r+1}
 =\partial_y^r(Y+1)y^r
 =\partial_y^r y^r(Y+r+1),
\]
which proves~\eqref{eq:weyl-factorial} by induction from $r=0$.
Apply $\partial_y^{m-2}$ to the second equation
in~\eqref{eq:target-monomials}. Since $\partial_y$ commutes with $x$,
\[
 E(Y)w=x^{m-1}\partial_y^{m-2}BF.
\]
Also, by the first equation in~\eqref{eq:target-linear},
\[
 [E(Y)-E(1+m\lambda)]w
 =\Delta_E(Y,1+m\lambda)HF.
\]
Consequently the operator and scalar polynomial
\begin{equation}\label{eq:minus-operator}
 \begin{aligned}
 P_-&=x^{m-1}\partial_y^{m-2}B
          -\Delta_E(Y,1+m\lambda)H,\\
 Q_-(u)&=E(1+m\lambda)
   =\prod_{k=1}^{m-2}
      \left(\frac{m(2m+1)}{m+1}u+k+1\right)
 \end{aligned}
\end{equation}
satisfy $P_-F=Q_-(u)w$.
The roots of $Q_-$ are the distinct negative rational numbers
\begin{equation}\label{eq:negative-roots}
 \rho_k=-\frac{(m+1)(k+1)}{m(2m+1)},\qquad 1\leq k\leq m-2.
\end{equation}

For a second equation, the commutators
\[
 [C,x]=(2m-1)x,\qquad [C,y]=(2m+1)y
\]
give, for every integer $j$,
\[
 x(C-2-j)=(C-(2m+1)-j)x,\qquad
 (C-(2m+1)-j)y=y(C-j).
\]
Applying these commutation identities successively to the factors of
$T$ gives
\[
 xT(C-2)=T(C-(2m+1))x,\qquad
 T(C-(2m+1))y=yT(C).
\]
The first equation in~\eqref{eq:target-monomials} and the second
annihilator in~\eqref{eq:annihilators} now give
\begin{align*}
 xT(C-2)w
 &=T(C-(2m+1))xw\\
 &=T(C-(2m+1))yCF\\
 &=yT(C)CF\\
 &=y\fall{(C)}{2m-1}F\\
 &=xy\fall{(A)}{m-1}\fall{(B)}m F.
\end{align*}
Cancel $x$ in the free module $N$ to obtain
\[
 T(C-2)w=y\fall{(A)}{m-1}\fall{(B)}m F.
\]
The second equation in~\eqref{eq:target-linear} gives
\[
 [T(C-2)-T(\lambda)]w=\Delta_T(C-2,\lambda)GF.
\]
Thus
\begin{equation}\label{eq:plus-operator}
 \begin{aligned}
 P_+&=y\fall{(A)}{m-1}\fall{(B)}m
          -\Delta_T(C-2,\lambda)G,\\
 Q_+(u)&=T(\lambda)
   =\prod_{j=1}^{2m-2}
      \left(\frac{2m+1}{m+1}u-j\right)
 \end{aligned}
\end{equation}
satisfy $P_+F=Q_+(u)w$.
The roots of $Q_+$ are
\[
 \frac{(m+1)j}{2m+1},\qquad 1\leq j\leq2m-2,
\]
and are strictly positive.

\subsection{Removing the scalar factors}

Define
\begin{equation}\label{eq:bezout-polynomials}
 \begin{aligned}
 \beta(u)
 &=\sum_{k=1}^{m-2}\frac{1}{Q_+(\rho_k)}
    \prod_{\substack{1\leq j\leq m-2\\j\ne k}}
        \frac{u-\rho_j}{\rho_k-\rho_j},\\
 \alpha(u)&=\frac{1-\beta(u)Q_+(u)}{Q_-(u)}.
 \end{aligned}
\end{equation}
The $\rho_k$ are distinct and negative, whereas the roots of $Q_+$
are positive. Every denominator in the expression for $\beta$ is
therefore a nonzero rational number, so $\beta\in\Q[u]$.
Substitution of $u=\rho_k$ leaves just the $k$-th summand and gives
$\beta(\rho_k)=1/Q_+(\rho_k)$.
The numerator defining $\alpha$ vanishes at every root of $Q_-$.
Since these roots are simple, the factor theorem shows that $Q_-$ divides
that numerator in $\Q[u]$. Hence $\alpha\in\Q[u]$ and
\[
 \alpha Q_-+\beta Q_+=1.
\]
Because these coefficients are central, the polynomial differential
operator
\begin{equation}\label{eq:final-operator}
 P=\alpha(u)P_-+\beta(u)P_+
\end{equation}
satisfies
\[
 PF=\alpha Q_-w+\beta Q_+w=w=ugf^{u-1}.
\]
Substituting $u=s+1$ gives an operator in
$\Q[x,y]\langle\partial_x,\partial_y\rangle[s]$ with
\[
 \bigl.P\bigr|_{u=s+1} f^{s+1}=(s+1)g f^s.
\]
This proves $g\in\af_{f,s+1}$.

\section{The Tjurina ideal and irreducibility}\label{sec:ideal}

\subsection{Nonmembership}

The second identity in~\eqref{eq:euler-polynomials} gives
$y^{2m-1}\in I_f$. Solving that identity for $f$ also gives
$f\in(f_x,f_y,y^{2m-1})$, since $m(2m+1)\ne0$. Therefore
\[
 I_f=(f_x,f_y,y^{2m-1}).
\]
Consider the following monic generators:
\begin{equation}\label{eq:groebner-generators}
 \begin{aligned}
 G_1&=x^{2m}+\frac{m}{2m+1}x^{m-1}y^m,\\
 G_2&=x^my^{m-1}+\frac{2m-1}{m}y^{2m-2},\\
 G_3&=y^{2m-1}.
 \end{aligned}
\end{equation}
They generate $I_f$ because $f_x=(2m+1)G_1$ and $f_y=mG_2$.
Use lexicographic order with $x>y$: exponents of $x$ are compared first,
and exponents of $y$ break ties.
For a nonzero polynomial $h$, let $\operatorname{LM}(h)$ denote its
largest monomial in this order, without its coefficient.
The leading monomials of~\eqref{eq:groebner-generators} are
\[
 x^{2m},\qquad x^my^{m-1},\qquad y^{2m-1}.
\]

For monic $G_i,G_j$, set
\[
 \begin{aligned}
 L_{ij}&=\operatorname{lcm}
       (\operatorname{LM}(G_i),\operatorname{LM}(G_j)),\\
 S(G_i,G_j)&=
 \frac{L_{ij}}{\operatorname{LM}(G_i)}G_i
 -\frac{L_{ij}}{\operatorname{LM}(G_j)}G_j.
 \end{aligned}
\]
The three $S$-polynomials have the following expressions:
\begin{equation}\label{eq:S-reductions}
 \begin{aligned}
 y^{m-1}G_1-x^mG_2
 &=-\frac{2m-1}{m}y^{m-1}G_2\\
 &\quad+
   \left(\frac{m}{2m+1}x^{m-1}
       +\frac{(2m-1)^2}{m^2}y^{m-2}\right)G_3,\\
 y^{2m-1}G_1-x^{2m}G_3
 &=\frac{m}{2m+1}x^{m-1}y^mG_3,\\
 y^mG_2-x^mG_3
 &=\frac{2m-1}{m}y^{m-1}G_3.
 \end{aligned}
\end{equation}
For the first line, expansion of the left side gives
\[
 \frac{m}{2m+1}x^{m-1}y^{2m-1}
 -\frac{2m-1}{m}x^my^{2m-2}.
\]
Subtracting $-((2m-1)/m)y^{m-1}G_2$ leaves
\[
 \frac{m}{2m+1}x^{m-1}y^{2m-1}
 +\frac{(2m-1)^2}{m^2}y^{3m-3},
\]
which is the stated multiple of $G_3$.
The other two lines follow by cancelling the leading terms.
Every product on the right side of an $S$-expression has leading
monomial strictly smaller than the corresponding $L_{ij}$.
For the first expression the $x$-exponents are $m$, $m-1$, and $0$,
all smaller than $2m$; for the second they are $m-1<2m$,
and for the third they are $0<m$.

Given $0\ne h\in I_f$, choose a representation
$h=\sum_{i=1}^3a_iG_i$, with $a_i\in\C[x,y]$, for which
\[
 M=\max_{a_i\ne0}\operatorname{LM}(a_i)\operatorname{LM}(G_i)
\]
is as small as possible. Such a choice exists because lexicographic
order on monomials is a well-order.
If $\operatorname{LM}(h)<M$, the terms of size $M$ cancel.
Let $J$ be the set of indices contributing to those terms, and let
$c_i$ be the leading coefficient of $a_i$ for $i\in J$.
Then $\sum_{i\in J}c_i=0$ and $|J|\geq2$.
For a fixed $i_0\in J$, the entire group of top products equals
\[
 \sum_{i\in J}c_i\frac{M}{\operatorname{LM}(G_i)}G_i
 =
 \sum_{\substack{i\in J\\i\ne i_0}}
 c_i\frac{M}{L_{ii_0}}S(G_i,G_{i_0}).
\]
Replace each $S$-polynomial by~\eqref{eq:S-reductions}, changing signs
if the indices are reversed.
The monomial order is compatible with multiplication, so every
replacement product has leading monomial strictly smaller than $M$.
All remaining terms of the original $a_iG_i$ already have this property.
We have obtained a representation with smaller maximum, a contradiction.
Thus $\operatorname{LM}(h)=M$, and some $\operatorname{LM}(G_i)$ divides
$\operatorname{LM}(h)$.

For $g=x^{m-1}y^{m+1}$, neither $x^{2m}$ nor $x^my^{m-1}$ divides $g$,
because $m-1<m$. Also $y^{2m-1}$ does not divide $g$, because
$m+1<2m-1$ for $m\geq3$.
The leading-term property therefore proves $g\notin I_f$.

\subsection{Irreducibility}

In the Laurent polynomial ring $\C[x^{\pm1},y^{\pm1}]$, put
\[
 \xi=x^{m+1}y^{-m},\qquad \eta=x^{-m}y^{m-1}.
\]
The exponent matrix has determinant
\[
 (m+1)(m-1)-m^2=-1,
\]
and its inverse gives
\[
 x=\xi^{1-m}\eta^{-m},\qquad
 y=\xi^{-m}\eta^{-m-1}.
\]
Thus these monomials define an invertible change of Laurent coordinates,
and
\[
 \frac{f}{x^my^m}=1+\xi+\eta.
\]
Substitution of $\eta=-1-\xi$ induces an isomorphism
\[
 \C[\xi^{\pm1},\eta^{\pm1}]/(1+\xi+\eta)
 \ \cong\ \C[\xi,\xi^{-1},(1+\xi)^{-1}].
\]
Indeed, the inverse sends $\xi$ to its residue class and
$(1+\xi)^{-1}$ to $-\eta^{-1}$.
The right side is a nonzero subring of $\C(\xi)$, hence a domain.
It follows that $1+\xi+\eta$ generates a proper prime ideal and is
irreducible. Multiplication by the Laurent unit $x^my^m$ shows that
$f$ is irreducible in $\C[x^{\pm1},y^{\pm1}]$.

If $f=ab$ with $a,b\in\C[x,y]$, one factor, say $a$, becomes a unit in this
Laurent ring. Such a polynomial is a nonzero constant times a monomial:
if $a^{-1}=h/(x^ry^t)$ with $h\in\C[x,y]$ and $r,t\geq0$, then
$ah=x^ry^t$, and unique factorization in $\C[x,y]$ gives this assertion.
Neither $x$ nor $y$ divides $f$, because
$f(0,y)=y^{2m-1}$ and $f(x,0)=x^{2m+1}$.
The monomial factor is therefore constant, proving irreducibility in
$\C[x,y]$.

Together with the functional equation and nonmembership proved above,
this proves Theorem~\ref{thm:main}.
The degrees $\deg f_m=2m+1$ are distinct, so the family contains
infinitely many counterexamples.

\medskip
\noindent\textsc{Qiyue Tang}\par
\noindent\textit{Email address:}
\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}


\begin{thebibliography}{99}

\bibitem[Àlvarez Montaner and Planas-Vilanova(2021)]{AlvarezPlanas2021}
J.~Àlvarez Montaner and F.~Planas-Vilanova,
\newblock Divisors of expected Jacobian type,
\newblock \emph{Math. Scand.} \textbf{127} (2021), no.~2, 161--184.
\newblock \href{https://doi.org/10.7146/math.scand.a-126042}{doi:10.7146/math.scand.a-126042}.

\bibitem[Bernstein(1972)]{Bernstein1972}
I.~N. Bernstein,
\newblock The analytic continuation of generalized functions with respect
to a parameter,
\newblock \emph{Funct. Anal. Appl.} \textbf{6} (1972), no.~4, 273--285.
\newblock \href{https://doi.org/10.1007/BF01077645}{doi:10.1007/BF01077645}.

\bibitem[Brian\c{c}on et~al.(1989)]{BGMM1989}
J.~Brian\c{c}on, M.~Granger, Ph.~Maisonobe and M.~Miniconi,
\newblock Algorithme de calcul du polyn\^ome de Bernstein : cas non
d\'eg\'en\'er\'e,
\newblock \emph{Ann. Inst. Fourier} \textbf{39} (1989), no.~3, 553--610.
\newblock \href{https://doi.org/10.5802/aif.1177}{doi:10.5802/aif.1177}.

\bibitem[Cassou-Noguès(1987)]{CassouNogues1987}
P.~Cassou-Noguès,
\newblock Étude du comportement du polynôme de Bernstein lors d'une
déformation à $\mu$ constant de $X^a+Y^b$ avec $(a,b)=1$,
\newblock \emph{Compos. Math.} \textbf{63} (1987), no.~3, 291--313.
\newblock \url{https://www.numdam.org/item/CM_1987__63_3_291_0/}.

\bibitem[Kashiwara(1976)]{Kashiwara1976}
M.~Kashiwara,
\newblock $B$-functions and holonomic systems. Rationality of roots of
$B$-functions,
\newblock \emph{Invent. Math.} \textbf{38} (1976), 33--53.
\newblock \href{https://doi.org/10.1007/BF01390168}{doi:10.1007/BF01390168}.

\bibitem[Kato(1981)]{Kato1981}
M.~Kato,
\newblock The $b$-function of a $\mu$-constant deformation of $x^7+y^5$,
\newblock \emph{Bull. College Sci. Univ. Ryukyus} \textbf{32} (1981), 5--10.

\bibitem[L\H{o}rincz and Yang(2026)]{LorinczYang2026}
A.~C. L\H{o}rincz and R.~Yang,
\newblock Filtrations on $D$-modules and multiplicities of roots of
Bernstein--Sato polynomials,
\newblock arXiv:2609.05215v2, 2026.
\newblock \url{https://arxiv.org/abs/2609.05215v2}.

\bibitem[Walther(2005)]{Walther2005}
U.~Walther,
\newblock Bernstein--Sato polynomial versus cohomology of the Milnor fiber
for generic hyperplane arrangements,
\newblock \emph{Compos. Math.} \textbf{141} (2005), no.~1, 121--145.
\newblock \href{https://doi.org/10.1112/S0010437X04001149}{doi:10.1112/S0010437X04001149}.

\bibitem[Walther(2015)]{Walther2015}
U.~Walther, with an appendix by A.~Leykin,
\newblock Survey on the $D$-module $f^s$,
\newblock in \emph{Commutative Algebra and Noncommutative Algebraic Geometry},
Vol.~I, Math. Sci. Res. Inst. Publ. \textbf{67},
Cambridge University Press, Cambridge, 2015, 391--430.
\newblock \href{https://doi.org/10.1017/9781107588530.014}{doi:10.1017/9781107588530.014}.

\bibitem[Yano(1978)]{Yano1978}
T.~Yano,
\newblock On the theory of $b$-functions,
\newblock \emph{Publ. Res. Inst. Math. Sci.} \textbf{14} (1978), no.~1, 111--202.
\newblock \href{https://doi.org/10.2977/prims/1195189282}{doi:10.2977/prims/1195189282}.

\end{thebibliography}
\end{document}